\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=30mm,top=28mm,bottom=28mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={A proposed proof of Wang's boundary area conjecture in dimensions four through eight},
  pdfauthor={Yuxuan Chen},
  pdfkeywords={Ricci curvature, convex boundary, area comparison, rigidity}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\sph}{\mathbb S}
\newcommand{\Sg}{\Sigma}
\newcommand{\area}{\dd A}
\newcommand{\dPair}{\dd A_x\,\dd A_p}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\eps}{\varepsilon}
\newcommand{\hess}{\operatorname{Hess}}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\tr}{tr}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[1]{\mbox{\url{https://doi.org/#1}}}
\allowdisplaybreaks[2]
\title{A proposed proof of Wang's boundary area conjecture\\
in dimensions four through eight}
\author{Yuxuan Chen}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $M$ be a compact connected Riemannian $n$-manifold with
nonnegative Ricci curvature and smooth nonempty boundary. Suppose
that all principal curvatures of $\partial M$ with respect to the
outward unit normal are at least $k>0$. For $4\le n\le 8$, we
propose a proof of Wang's conjectured bound
$k^{n-1}|\partial M|\le |\mathbb{S}^{n-1}|$, with equality only for
the closed Euclidean ball of radius $1/k$. The argument combines
radial volume comparison from a boundary point with a divergence
inequality on $\partial M$. Averaging over the two orientations of a
minimizing chord leads to an inequality involving its length and
the angles it makes with the endpoint normals. In dimension eight,
a boundary Poincar\'e inequality compensates for a change of sign
in the angular weight. The proposed estimate also controls the
integral of the excess mean curvature and a weighted mean square
deviation from the chord identity of the Euclidean ball.
Separate Lean~4 proofs establish the area bound and characterize
equality by Riemannian isometry in each dimension from four through
eight. The quantitative deficit estimates lie outside the scope of
these formal proofs.
To the best of my knowledge, no part of this work has been both
checked and understood by a human.
\end{abstract}


\section{Introduction}\label{sec:intro}
Let $(M^n,g)$ be a compact connected Riemannian manifold with smooth
nonempty boundary $\Sg$. Denote the induced metric by $\gamma$ and
the outward unit normal by $\nu$. Our conventions for the second
fundamental form and the mean curvature of $\Sg$ are
\[
 C(X,Y)=\langle\nabla_X\nu,Y\rangle,\qquad H=\tr_\gamma C .
\]
Thus $H=n-1$ on the boundary of the Euclidean unit ball.

In 1999 Hui-Hsien Wang \cite[Remark~3]{HHW} asked whether nonnegative
Ricci curvature implies
\[
 \lambda\left(\frac{|\Sg|}{|\sph^{n-1}|}\right)^{1/(n-1)}\le 1,
 \qquad
 \lambda=\min_{\substack{x\in\Sg,\ X\in T_x\Sg\\ |X|=1}} C_x(X,X).
\]
For $\lambda>0$, rescaling the metric gives the formulation of
Xiaodong Wang \cite[Conjecture~2]{XW}. He proved the inequality and
characterized equality in dimension three \cite[Theorem~7]{XW}.
We propose a proof of the following statement for $4\le n\le 8$.

\begin{theorem}\label{thm:area}
Let $4\le n\le8$. If $\Ric_M\ge0$ and $C\ge k\gamma$ for some $k>0$, then
\begin{equation}\label{eq:area}
 k^{n-1}|\Sg|\le|\sph^{n-1}|.
\end{equation}
Equality holds if and only if $M$ is isometric to the closed Euclidean
ball of radius $1/k$.
\end{theorem}

The proposed area bound would also imply the sharp volume bound
$k^n|M|\le|\sph^{n-1}|/n$, with the same equality case.
Indeed, the inequality of Ros \cite{Ros}, in the form stated in
\cite[Theorem~6]{XW}, gives
\[
 |M|\le\frac{n-1}{n}\int_\Sg H^{-1}\,\area\le\frac{|\Sg|}{nk}.
\]
The extension of both bounds to complete manifolds with the same
curvature and boundary conditions would follow from the compactness
theorem of Yan and Zhu
\cite[Theorem~1.2]{YZ}.

\subsection{The area deficit}
We replace $g$ by $k^2g$. This divides the principal curvatures by $k$
and multiplies boundary area by $k^{n-1}$. In this normalization write
\[
 k=1,\qquad m=n-1,\qquad A=|\Sg|,\qquad \omega_m=|\sph^m|.
\]
A minimizing chord is a unit-speed minimizing geodesic in $M$ joining
two distinct boundary points. For $p,x\in\Sg$ put $r=d_M(p,x)$ and
$t=r/2$. We call $(p,x)$ regular if the minimizing chord
$\eta:[0,r]\to M$ from $p$ to $x$ is unique and the endpoints are
nonconjugate along it. For such a pair define
\begin{equation}\label{eq:angles}
 a=-\langle\dot\eta(0),\nu_p\rangle,\qquad
 b=\langle\dot\eta(r),\nu_x\rangle .
\end{equation}
Almost every pair is regular by Lemma~\ref{lem:regular}.
On the Euclidean unit ball, $\eta$ is a straight segment and
$a=b=t$. For a general $M$, measure the deviation from this identity by
\begin{equation}\label{eq:defect}
 \cE=\frac1{2A}\int_{\Sg\times\Sg}
       \frac{(t-a)^2+(t-b)^2}{t^m}\,\dPair ,
\end{equation}
where the integral is taken over regular pairs.

\begin{corollary}\label{cor:deficit}
Under the normalized hypotheses of Theorem~\ref{thm:area},
\begin{equation}\label{eq:quant}
  \omega_m-A\ \ge\ c_n\int_\Sg(H-m)\,\area+d_n\cE .
\end{equation}
One may take the following constants.
\begin{center}
\begin{tabular}{@{}c@{\qquad}ccccc@{}}
\toprule
$n$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\midrule
$c_n$ & $1/2$ & $21/100$ & $1/4$ & $77/1250$ & $1/100$\\
$d_n$ & $1/4$ & $9/725$ & $1/16$ & $7/10175$ & $1/31250$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

For instance, in dimension four the estimate reads
\[
 \int_\Sg H\,\area+\tfrac12\cE\le 2\omega_3+A .
\]
Since $C-\gamma$ is positive semidefinite, its Hilbert--Schmidt norm
is at most its trace $H-m$. In particular, for fixed $n$ the convergence
$A\to\omega_m$ implies both $\|C-\gamma\|_{L^1(\Sg)}\to0$ and
$\cE\to0$. We do not assert that the constants in \eqref{eq:quant}
are optimal.

\subsection{The comparison argument}
Under the stronger assumption $\sec_M\ge0$, the Gauss equation gives
$\sec_\Sg\ge1$. The boundary is connected, so Bishop's volume
comparison gives $A\le\omega_m$. With only a Ricci lower bound the
corresponding calculation for a unit tangent vector $X$ gives
\[
 \Ric_\Sg(X,X)=\Ric_M(X,X)-K_M(X,\nu)
          +H C(X,X)-|C(X,\cdot)|^2 .
\]
The term $-K_M(X,\nu)$ prevents a direct application of the same
comparison. In dimension three, Xiaodong Wang combined the boundary
eigenvalue estimate of Changyu Xia \cite{Xia} with the topology of
$\Sg$ and Hersch's inequality \cite{Hersch}. A variational result in
the first version of Li and Zhao \cite[Theorem~1.3]{LZ} shows that
Wang's scale-invariant functional has nonpositive right derivative at
the Euclidean ball under conformal deformations satisfying the
linearized curvature and convexity inequalities.

Our starting point is the dependence of two comparison formulas on
the terminal angle of a chord. Fix $p\in\Sg$. Let $J$ denote the
radial volume density from $p$ and let $V=\nabla^\Sg r$. At a regular
endpoint the change of variables from the initial direction $\theta$
to $x$, and the divergence of $V/b$, give
\[
 b\,\dd A_x=J(r,\theta)\,\dd\theta,\qquad
 \Div_\Sg(V/b)=\frac{\Delta_M r}{b}-H-\frac{C(V,V)}{b^2}.
\]
The Ricci bound controls both $J$ and $\Delta_M r$. The divergence
identity and its weak formulation are adapted from the comparison
with an interior domain in Chao Xia and Jincong Zheng
\cite[Lemmas~5.7 and~5.8]{XZ}. With the pole on $\Sg$ itself, $b$
tends to zero at the pole. Section~\ref{sec:poles} gives the growth
condition on the radial weight that makes the boundary flux there vanish.

The polar integral admits a weight $w(a)$ depending on the initial
angle, whereas the divergence inequality involves the terminal angle.
Reversing the chord interchanges $a$ and $b$. This leads to the
symmetric expression $b w(a)+a w(b)$ in
Proposition~\ref{prop:pair}. Chord lengths and endpoint angles also
appear in Kloeckner and Kuperberg's treatment of the Cartan--Hadamard
isoperimetric problem \cite{KK}.

In dimensions four and six a constant $w$ suffices, and the difference
between the two sides factors as a square times a positive function
(Section~\ref{sec:elementary}). In dimensions five and seven, equality
and stationarity at $t=a=b$ determine a differential equation for the
radial weight (Section~\ref{sec:odd}). In dimension eight the resulting
angular weight changes sign. We use the boundary Poincar\'e inequality
for $1-r^2/2$, which restricts to a first spherical harmonic on the
unit ball. The average of this function depends on the pole.
Section~\ref{sec:eight} treats the two averages separately, and
Appendix~\ref{app:disc} gives the polynomial estimates for both short and long chords.

\section{Comparison from a boundary pole}\label{sec:poles}

\subsection{Minimizing chords}
We need a change of variables from inward directions at $p$ to
endpoints on $\Sg$. Xia and Zheng \cite[Lemma~5.4 and Proposition~5.5]{XZ}
study the corresponding endpoint map for normal geodesics from an
interior hypersurface. Here both endpoints lie on $\Sg$.

\begin{lemma}\label{lem:regular}
The open segment of every minimizing chord lies in $M^\circ$. The chord meets $\Sg$ transversely at both ends. For each fixed $p\in\Sg$, the
nonregular endpoints form a set of area zero. Regular pairs form an
open set on which $r,a,b$ are smooth. Uniformly as $r\downarrow0$,
\begin{equation}\label{eq:short}
  a\asymp r,\qquad b\asymp r .
\end{equation}
For every $\delta>0$, the two cosines have a uniform positive lower
bound along minimizing chords of length at least $\delta$.
\end{lemma}

\begin{proof}
Extend the metric smoothly across the boundary, and let $\rho$ be
signed distance to $\Sg$, positive outside $M$. At $\Sg$ the Hessian
of $\rho+\rho^2$ is $C+2\,\dd\rho\otimes\dd\rho$, with $C$ extended by
zero in the normal direction. This Hessian stays positive definite
in a collar where $\rho+\rho^2$ has the sign of $\rho$. In a sufficiently
small convex normal neighborhood in the collar, the ambient minimizing
segment between two distinct points of $M$ lies in $M^\circ$ except
possibly at its endpoints. This follows by strict convexity of
$\rho+\rho^2$ along the segment. Local replacement now shows that
every nonconstant intrinsic minimizer is a geodesic with open segment
in $M^\circ$. Such minimizers exist by compactness. Tangency at an
endpoint would give $(\rho\circ\eta)'=0$ and
$(\rho\circ\eta)''>0$ there, a contradiction. The uniform assertion
away from $r=0$ follows by compactness of the family of minimizers
with lengths in $[\delta,\operatorname{diam} M]$.

For short chords Taylor's formula gives
\[
  0=-ra+\tfrac12 r^2(\hess\rho)_p(\dot\eta(0),\dot\eta(0))+O(r^3).
\]
It follows first that $a=O(r)$, and then that the Hessian in this formula
is at least $1-a^2$. Thus $a\ge r/4$ for all sufficiently short chords.
Reversing the segment gives the estimate for $b$.

Fix $p$. The restriction of $r$ to $\Sg\setminus\{p\}$ is locally
semiconcave. Indeed, for an endpoint $x$ choose a minimizer and let
$y=\eta(r-s)$, where $s>0$ is small. The function
\[
  x'\longmapsto r(x)-s+d_M(y,x')
\]
is an upper support for $r$ at $x$. By the local convexity just proved,
the last distance agrees near $x$ with the smooth ambient distance from
$y$. On compact subsets away from $p$ one can take $s$ fixed and
the coordinate Hessians of the supports uniformly bounded above,
using finitely many normal neighborhoods and distances between $s/2$
and $2s$. The resulting upper quadratic support inequality proves
semiconcavity. At a differentiability point all supports have the
same tangential gradient. Since the terminal normal component is
positive and the speed is one, the terminal velocities coincide.
Uniqueness for the geodesic equation gives a unique minimizer.

For an inward unit vector $\theta$ at $p$ write $L(\theta)$ for the
first return time to $\Sg$ when finite, and set
\[
 X(\theta)=\exp_p(L(\theta)\theta).
\]
At a transverse first return, $L$ and $X$ are smooth locally. In fact
nearby geodesics enter the interior at the start, stay there on the
compact middle part, and cross the boundary near the endpoint by the
implicit function theorem. If $x$ is conjugate to $p$ along a minimizing
chord, a nonzero angular variation $\xi$ gives a Jacobi field
$\cJ_\xi$ vanishing at $L$. Then
\[
  \dd X(\xi)=\cJ_\xi(L)+\dot\eta(L)\,\dd L(\xi),\qquad
  0=\dd(\rho\circ X)(\xi)=b\,\dd L(\xi).
\]
Thus $x$ is a critical value of $X$. Sard's theorem in countably
many such charts and almost everywhere differentiability of $r$
prove the measure assertion. At a regular pair the inverse function
theorem gives a smooth geodesic branch for nearby endpoints.
Any competing minimizers along a sequence tending to the pair would
converge subsequentially to its unique minimizer, hence belong to the
same branch. This proves openness and smoothness, including a local
smooth distance branch up to the boundary at $x$.
\end{proof}

\subsection{The angular integral}
Let $\sph^m_+(p)$ be the open inward unit hemisphere at $p$ and
$a(\theta)=-\langle\theta,\nu_p\rangle$. For a nonnegative continuous
function $w$ on $[0,1]$, define
\begin{equation}\label{eq:Kw}
 K_w=2^m\int_{\sph^m_+(p)} w(a(\theta))\,\dd\theta .
\end{equation}
This number is independent of $p$.

\begin{lemma}\label{lem:polar}
For every $p\in\Sg$,
\begin{equation}\label{eq:polar}
 \int_\Sg \frac{b\,w(a)}{t^m}\,\dd A_x\le K_w .
\end{equation}
If $w>0$ and equality holds, almost every inward direction gives
a regular minimizing chord and the radial volume density along that
chord is Euclidean up to the endpoint.
\end{lemma}

\begin{proof}
Write $J(s,\theta)$ for the polar volume density from $p$. There is
no conjugate point in the open segment of a minimizing chord.
Otherwise the index form on the extended manifold would have a
negative direction with zero endpoint values. Approximation in
$H^1_0$ by smooth fields supported in the open segment preserves
strict negativity. The resulting variation is supported inside $M$,
contrary to minimality.

Along a regular minimizing chord let $S$ be the radial shape operator
and $h=\tr S=(\log J)'$. Taking the trace in the Riccati equation gives
$h'=-|S|^2-\Ric(\dot\eta,\dot\eta)$. With $u=h-m/s$ this becomes
\begin{equation}\label{eq:riccati}
 (s^2u)'=-s^2\left(\frac{u^2}{m}+
       \left|S-\frac hm I\right|^2+\Ric(\dot\eta,\dot\eta)\right).
\end{equation}
Since $u=O(s)$ at the pole, $h\le m/s$ and $J(s,\theta)/s^m$
is nonincreasing from $1$. In particular $\Delta_M r\le m/r$
at a regular endpoint. Here $\Delta_M r$ is evaluated on the smooth
radial branch from Lemma~\ref{lem:regular}.

Let $\Omega_p$ be the open set of directions giving regular minimizing
chords. Orthogonal projection onto $\dot\eta(L)^\perp$ removes the
term $\dot\eta(L)\dd L$ from $\dd X$ and multiplies area on
$T_x\Sg$ by $b$. The remaining angular Jacobian is $J(L,\theta)$.
Thus $b\,\dd A_x=J(L,\theta)\,\dd\theta$. By
Lemma~\ref{lem:regular}, $X$ maps $\Omega_p$ injectively onto a set
of full area. It follows that
\[
 \int_\Sg\frac{b\,w(a)}{t^m}\,\dd A_x
  =2^m\int_{\Omega_p} w(a(\theta))
       \frac{J(L(\theta),\theta)}{L(\theta)^m}\,\dd\theta
  \le K_w .
\]
For positive $w$, equality forces the complement of $\Omega_p$ to
have measure zero and $J(L,\theta)/L^m=1$ almost everywhere on
$\Omega_p$. Monotonicity gives the assertion along each such chord.
\end{proof}

\subsection{A weighted divergence inequality}
For a nonnegative $C^1$ function $g_0$ on $(0,\infty)$ assume
\begin{equation}\label{eq:growth}
  g_0(t)=O(t^{3-m}),\qquad g'_0(t)=O(t^{2-m})
   \qquad(t\downarrow0).
\end{equation}
For $0<z\le1$ write
\begin{equation}\label{eq:D}
 D[g_0](t,z)=g_0(t)\left(\frac{m}{2tz}-(m-1)-\frac1{z^2}\right)
           +\frac{g'_0(t)}2\left(\frac1z-z\right).
\end{equation}

\begin{lemma}\label{lem:div}
For each $p\in\Sg$ and each such $g_0$,
\begin{equation}\label{eq:div}
 \int_\Sg D[g_0](t,b)\,\dd A_x
 \ \ge\ \int_\Sg g_0(t)(H(x)-m)\,\dd A_x .
\end{equation}
\end{lemma}

\begin{proof}
At a regular endpoint put $V=\nabla^\Sg r$, so
$\nabla^M r=V+b\nu$ and $|V|^2=1-b^2$.
The Gauss formula and $\hess_M r(\nabla^M r,\cdot)=0$ give
\[
\begin{aligned}
 \Div_\Sg V&=\Delta_M r-\hess_M r(\nu,\nu)-Hb,\\
 V(b)&=\hess_M r(V,\nu)+C(V,V)
       =-b\,\hess_M r(\nu,\nu)+C(V,V).
\end{aligned}
\]
Consequently
\[
 \Div_\Sg(V/b)=\frac{\Delta_M r}{b}-H-\frac{C(V,V)}{b^2}.
\]
This is the boundary-pole version of the identity in
\cite[Lemma~5.7]{XZ}. Since $\langle\nabla^\Sg t,V/b\rangle=(1/b-b)/2$,
the field $F=g_0(t)V/b$ satisfies
\begin{equation}\label{eq:loss}
 D[g_0](t,b)-\Div_\Sg F
  =g_0(t)\left(\frac{m/r-\Delta_M r}{b}
        +H-m+\frac{(C-\gamma)(V,V)}{b^2}\right).
\end{equation}
In particular, the right side is at least $g_0(t)(H-m)$.

A singular divergence can be supported on the cut locus. Following the proof
of \cite[Lemma~5.8]{XZ}, we mollify $r$ by nonnegative kernels
on a smaller chart compactly contained in a coordinate neighborhood
away from $p$. The smooth approximants $r_j$
have coordinate Hessians uniformly bounded above by semiconcavity.
By Lemma~\ref{lem:regular}, $|\nabla^\Sg r|$ is bounded away from one
almost everywhere on the larger chart. Comparing the metric at points
in the support of the mollifier and using convexity of the norm gives
$|\nabla^\Sg r_j|\le1-\delta$ for some $\delta>0$ and all large $j$.
In particular the covariant Hessians are also uniformly bounded above.

Put $b_j=(1-|\nabla^\Sg r_j|^2)^{1/2}$ and
$F_j=g_0(r_j/2)\nabla^\Sg r_j/b_j$. The coefficient contracting the
covariant Hessian in $\Div_\Sg F_j$ is
\[
 g_0(r_j/2)\left(\frac{\gamma^{-1}}{b_j}
       +\frac{\nabla^\Sg r_j\otimes\nabla^\Sg r_j}{b_j^3}\right).
\]
It is positive semidefinite and uniformly bounded. The first derivative
term is bounded as well, so $\Div_\Sg F_j$ has a uniform upper bound.
On the regular open set $r_j\to r$ locally in $C^2$. For a nonnegative
smooth test function $\phi$ supported in the chart, dominated
convergence for the fields and the reverse Fatou inequality for
their divergences give
\begin{align*}
 -\int_\Sg\langle\nabla^\Sg\phi,F\rangle\,\area
 &=\lim_j\int_\Sg\phi\,\Div_\Sg F_j\,\area\\
 &\le \int_\Sg\phi\big(D[g_0](t,b)-g_0(t)(H-m)\big)\,\area .
\end{align*}
Here we used \eqref{eq:loss} on the regular set of full measure.
A partition of unity gives the inequality off the pole.

Finally \eqref{eq:short} and \eqref{eq:growth} imply
$|F|=O(r^{2-m})$ and $D[g_0](t,b)=O(r^{1-m})$. Take a cutoff
vanishing for $r\le\delta$ and equal to one for $r\ge2\delta$, with
gradient bounded by a constant times $\delta^{-1}$. For small $\delta$
its transition lies in a normal neighborhood of $p$. The area of the
transition annulus is $O(\delta^m)$, so the flux error is
$O(\delta^{-1}\delta^{2-m}\delta^m)=O(\delta)$. Passing to the limit
proves \eqref{eq:div}.
\end{proof}

The short chord estimates are uniform in $p$ by compactness.
Near the diagonal the integrands in \eqref{eq:polar} and \eqref{eq:div}
are $O(r^{1-m})$ and that in \eqref{eq:defect} is $O(r^{2-m})$.
In particular all three are absolutely integrable on the product.

\section{The two-point inequality and rigidity}\label{sec:pair}

For a radial weight $g_0$ set
\begin{equation}\label{eq:E}
 E(t,z)=t^m(1+D[g_0](t,z)).
\end{equation}
In dimension eight we will add a term with nonnegative integral and
allow $g_0$ to depend on the pole. We include this possibility in the
next proposition.

\begin{proposition}\label{prop:pair}
Let $w$ be continuous and strictly positive on $[0,1]$. For each pole
$p$ let $g_p$ satisfy \eqref{eq:growth} uniformly, with $g_p\ge c>0$.
Suppose $g_p$ and $g'_p$ depend continuously on $(p,t)$ for $t>0$.
Let $U_p(x)$ be integrable on the product with
$\int_\Sg U_p(x)\,\dd A_x\ge0$ for almost every $p$. Write
\[
 E_p(x)=t^m\big(1+D[g_p](t,b)+U_p(x)\big).
\]
If there is a constant $d>0$ such that for almost every regular pair
\begin{equation}\label{eq:pair}
 E_p(x)+E_x(p)
 \le b w(a)+a w(b)-d\big((t-a)^2+(t-b)^2\big),
\end{equation}
then
\begin{equation}\label{eq:gap}
 K_w-A\ge c\int_\Sg(H-m)\,\area+d\cE .
\end{equation}
If $A=K_w$, then $M$ is isometric to the closed Euclidean unit ball.
\end{proposition}

\begin{proof}
Upon reversal of a chord, $a,b$ are interchanged and $t$ is unchanged.
Integrate \eqref{eq:pair} after division by $2t^m$. Using
Lemmas~\ref{lem:div} and~\ref{lem:polar} in this order gives
\begin{align}
 A^2+cA\int_\Sg(H-m)\,\area+dA\cE
 &\le\int_{\Sg^2} \frac{E_p(x)}{t^m}\,\dPair+dA\cE\notag\\
 &\le\int_{\Sg^2}\frac{b w(a)}{t^m}\,\dPair
 \le A K_w .\label{eq:chain}
\end{align}
Division by $A$ gives \eqref{eq:gap}.

Suppose $A=K_w$. By Fubini's theorem we may fix $p$ for which
\eqref{eq:polar} is an equality and $a=b=t$ for almost every $x$.
The change of variables in Lemma~\ref{lem:polar} has strictly positive
Jacobian on $\Omega_p$. Hence for almost every inward direction,
\[
 L(\theta)=2a(\theta),\qquad J(s,\theta)=s^m\quad(0<s\le L(\theta)).
\]
Equation~\eqref{eq:riccati} gives $S=I/s$ along each of these rays.
For an angular Jacobi field with $\cJ_\xi(0)=0$ and
$\cJ'_\xi(0)=\xi\perp\theta$ we have
$\cJ'_\xi=S\cJ_\xi=\cJ_\xi/s$. Thus
\begin{equation}\label{eq:Jac}
 \cJ_\xi(s)=s P_s\xi ,
\end{equation}
where $P_s$ denotes parallel transport.

The set of such directions is dense. Approximate any inward direction
$\theta$ by a sequence $\theta_i$ in this set and any
$\xi\perp\theta$ by $\xi_i\perp\theta_i$. Use the parameter
$s_i=2\tau a(\theta_i)$ with $0\le\tau\le1$. In a smooth complete
extension of the metric, geodesics and their Jacobi fields depend
continuously on the initial data. The limiting segment stays in $M$,
ends on $\Sg$, and minimizes because its length agrees with the limit
of the intrinsic distances. It satisfies \eqref{eq:Jac}. Its open
segment lies in the interior by Lemma~\ref{lem:regular}, and its
terminal cosine is $a(\theta)>0$. Its first return therefore occurs
at $2a(\theta)$ for every inward direction.

It follows from \eqref{eq:Jac} and the Gauss lemma that $\exp_p$ is a
local isometry on the Euclidean ball
\[
 \{s\theta:0<s<2a(\theta)\}
   =\{v\in T_pM:|v+\nu_p|<1\}.
\]
Every point of $M^\circ$ is reached by a minimizer from $p$ before
its first return, which proves surjectivity onto $M^\circ$. If two
rays meet at an interior point, their lengths to that point agree.
Unless the rays coincide, their terminal velocities differ. Extend
one ray slightly while it still minimizes. Following the other ray
to the intersection and then the extension gives a curve of the
same length with a corner that can be shortened in $M^\circ$.
This contradiction proves injectivity. The intrinsic distance of
$M^\circ$ agrees there with the distance in $M$, since a curve meeting
$\Sg$ can be pushed inward in a collar with arbitrarily small change of
length. Taking metric completions proves the assertion.
\end{proof}

In each application $K_w=\omega_m$. To see this, apply
\eqref{eq:chain} to the unit ball with the same angular weight.
There $C=\gamma$, $\Delta_M r=m/r$ and $J(s,\theta)=s^m$, so both
geometric comparisons are equalities. The cutoff error tends to zero.
We choose the weights so that \eqref{eq:pair} is an equality on the
ball, where $a=b=t$ and $\cE=0$, and so that the added term $U_p$
has integral zero there. This gives $\omega_m^2=\omega_m K_w$.

For $4\le n\le7$ we take $U_p=0$ and $g_p=g_0$ independent of $p$.
The remaining task in these dimensions is to prove
\begin{equation}\label{eq:scalar}
 E(t,a)+E(t,b)+d_n\big((t-a)^2+(t-b)^2\big)
 \le b w(a)+a w(b)
\end{equation}
for $t>0$ and $0<a,b\le1$, with equality when $t=a=b$.

\section{Dimensions four and six}\label{sec:elementary}
In these dimensions $w$ is constant. In fact we can compare the two
integrals for each fixed pole separately. For $m=3$ take $g_0=1/2$
and $w=1/4$. Substitution in \eqref{eq:E} gives
\begin{equation}\label{eq:four}
 zw-E(t,z)=\frac{(t-z)^2(z+2t)}{4z^2}.
\end{equation}
For $m=5$ take $g_0=1/4+1/(8t^2)$ and $w=1/16$. Then
\begin{equation}\label{eq:six}
 zw-E(t,z)=\frac{(t-z)^2}{16z^2}
 \big[z+2t(2t^2-zt+1)\big].
\end{equation}
Since $2t^2-zt+1=2(t-z/4)^2+1-z^2/8>0$ and $z\le1$,
the right sides of \eqref{eq:four} and \eqref{eq:six} are bounded
below by $(t-z)^2/4$ and $(t-z)^2/16$, respectively. These estimates
hold for every $t>0$. Summing at $z=a,b$ yields \eqref{eq:scalar}.
In both cases $w=2^{1-m}$ and $K_w=\omega_m$ also follows directly
from \eqref{eq:Kw}. The lower bounds $g_0\ge1/2$ and $g_0\ge1/4$
give the stated values of $c_n$.

\section{Dimensions five and seven}\label{sec:odd}
\subsection{The equation for the radial weight}
We now take $m=4$ or $6$. The equality condition on the unit ball
requires $zw(z)=E(z,z)$ for $0<z\le1$. With $a=b=z$ in
\eqref{eq:scalar}, this means that $t\mapsto E(t,z)$ has a maximum
at $t=z$. We seek a smooth weight on $0<t<1$ and first impose the
stationarity condition $E_t(t,t)=0$, where the subscript differentiates
only the first variable.

With $F=t^m g_0$, equation~\eqref{eq:E} becomes
\begin{equation}\label{eq:EF}
 E(t,z)=t^m+(1-m-z^{-2})F+\frac{mz}{2t}F+
                    \frac{z^{-1}-z}{2}F'.
\end{equation}
Multiplying $E_t(t,t)=0$ by $2t$ gives
\[
 (1-t^2)(F''-2F'/t)-mtF'-mF=-2mt^m.
\]
Putting $F=t^3G$ removes the singular power allowed in
\eqref{eq:growth}. The equation is
\begin{equation}\label{eq:ode}
 \cL G:=(1-t^2)G''+\left(\frac4t-(4+m)t\right)G'-4mG
        =-2mt^{m-3}.
\end{equation}

\begin{lemma}\label{lem:ode}
For every integer $m\ge4$, equation~\eqref{eq:ode} has a unique
solution analytic at both endpoints of $[0,1]$. It satisfies
$G'(0)=0$ and $G'(1)=2-4G(1)$.
\end{lemma}
\begin{proof}
At zero the coefficient of $t^{-1}$ forces $p_1=0$ for
$G=\sum_{j\ge0}p_j t^j$. Equating the remaining coefficients gives
\[
 (j+2)(j+5)p_{j+2}=[j(j+m+3)+4m]p_j
                -2m\,\delta_{j,m-3} .
\]
For each $p_0$ the series converges for $|t|<1$ by the ratio test
on each parity. At the other endpoint set $s=1-t$. The left side of
\eqref{eq:ode} becomes
\[
 s(2-s)G_{ss}+\big((4+m)(1-s)-4/(1-s)\big)G_s-4mG.
\]
In the coefficient of $s^j$ the next series coefficient has multiplier
$(j+1)(2j+m)$. Thus $G(1)$ is free, and the constant term gives the
stated derivative at one. Multiplying by $1-s$ gives a recursion
that for large $j$ involves only the two preceding coefficients with bounded
multipliers, so the series has a positive radius of convergence.

Extend both families of solutions to $t=1/2$ and match value and
derivative. The homogeneous matching problem has trivial kernel.
Indeed a positive maximum of a homogeneous solution is impossible
in the interior by the negative zeroth order coefficient, at zero by
$5G''(0)=4mG(0)$, and at one by $G'(1)=-4G(1)$. Apply the same
argument to the negative of the solution. The matching conditions therefore determine the two endpoint
values uniquely.
\end{proof}

On $0<t\le1$ set $g_0=t^{3-m}G$. From \eqref{eq:EF} we obtain
\begin{equation}\label{eq:weight}
 w(z)=z^{m-1}-\frac m2 z^2G(z)+
           \frac{1-z^2}{2}\big(G(z)+zG'(z)\big).
\end{equation}

Define $w(0)$ by continuity. Differentiating \eqref{eq:weight} and eliminating $G''$ by \eqref{eq:ode} gives
\begin{equation}\label{eq:wp}
 w'(t)=(m-1)tG(t)-G'(t)-t^{m-2}.
\end{equation}
We first record the identity that will also be used in dimension eight. Set
\[
 W(z,t)=\int_0^1(1-y)w''((1-y)t+yz)\,\dd y.
\]
For $0<t,z\le1$, with the quotient extended by continuity to $z=t$,
\begin{equation}\label{eq:angular}
 \begin{aligned}
 L(t,z)&=\frac{z^2(zw(z)-E(t,z))}{(t-z)^2}\\
 &=tG+\frac z2(G-tG')+z^2w'(t)+z^3W(z,t).
 \end{aligned}
\end{equation}
Indeed $E_z(t,t)=(tw(t))'$ by stationarity. In the variable $z$, subtract the first-order Taylor polynomial of $zw(z)$ at $t$ and divide by $(z-t)^2$ to obtain $w'(t)+zW(z,t)$. In \eqref{eq:EF} only $-F/z^2+F'/(2z)$ contributes to the corresponding remainder of $E$. The identities
\[
 \frac1z-\frac1t+\frac{z-t}{t^2}=\frac{(z-t)^2}{zt^2},\qquad
 \frac1{z^2}-\frac1{t^2}+\frac{2(z-t)}{t^3}
 =\frac{(z-t)^2(2z+t)}{z^2t^3}
\]
give \eqref{eq:angular} on substituting $F=t^3G$.

Write $\mathcal F$ for the expression at one endpoint. Here $\mathcal F=E$. It suffices to find $\Psi_t$ and $\delta>0$ such that
\begin{align}
 zw(z)-\mathcal F(t,z)&\ge\delta(t-z)^2+\Psi_t(z),\label{eq:endpoint}\\
 \Psi_t(a)+\Psi_t(b)&\ge(a-b)(w(a)-w(b)).\label{eq:exchange}
\end{align}
Adding \eqref{eq:endpoint} at $a,b$ and using \eqref{eq:exchange} gives the desired comparison because $aw(a)+bw(b)-bw(a)-aw(b)=(a-b)(w(a)-w(b))$. All terminating decimals below denote exact rationals.

\subsection{Bounds from the endpoint series}
Put $s=1-t$, $G(1-s)=\sum_{j\ge0}a_js^j$, $v=G(1)$ and $a_{-1}=0$. Multiplying \eqref{eq:ode} by $1-s$ and comparing coefficients gives
\begin{equation}\label{eq:rec}
 \begin{aligned}
 D_j a_{j+1}&=A_j a_j-B_j a_{j-1}-2m(-1)^j\binom{m-2}{j},\\
 D_j&=(j+1)(2j+m),\quad A_j=3j^2+(5+2m)j+4m,\\
 B_j&=j^2+(m+1)j+3m-2.
 \end{aligned}
\end{equation}
Thus $a_1=4v-2$ and $A_j-B_j-D_j=2(j+1)$.

\begin{lemma}\label{lem:tail}
For $m=4,6$ the coefficients $a_j$ with $j\ge m-2$ are nonzero and have the same sign. For $r_j=a_j/a_{j-1}$,
\[
 \frac12<r_j<\frac35\quad
 (m=4,\ j\ge3\quad\text{or}\quad m=6,\ j\ge6).
\]
For $m=6$ we also have $.58<r_5<.61$.
\end{lemma}
\begin{proof}
For $j\ge m-1$, putting $d_j=a_j-a_{j-1}$ gives
\[
 d_{j+1}=(B_j/D_j)d_j+2a_j/(2j+m).
\]
Since $B_j/D_j\to1/2$, for every $\eps>0$ and all sufficiently large $j$,
\[
 |a_{j+1}|+2|d_{j+1}|\le |a_j|+3|d_{j+1}|
 \le(1+\eps)(|a_j|+2|d_j|).
\]
The series converges for $|s|<1$ and agrees with $G(1-s)$ there for $0\le s<1$ by uniqueness. Two consecutive zeros in the tail would give a polynomial of degree at most $m-3$ by backward recurrence. This is impossible as seen from
\[
 \cL(t^i)=i(i+3)t^{i-2}-[i(i+m+3)+4m]t^i.
\]
The nonzero coefficient of degree $m-3$ would force nonzero coefficients in every lower odd degree, including degree one, contrary to $G'(0)=0$.

If $a_j>0$ and $a_j\ge a_{j-1}$ for some $j\ge m-1$, all subsequent terms are positive and strictly increasing. This contradicts finiteness of $G(0)$ as $s\uparrow1$. The same argument applies to the negative sequence. An isolated zero gives one of these alternatives at the next step. Thus $0<r_j<1$ for $j\ge m-1$.

Write $Q_j(x)=A_jx-D_jx^2-B_j$. Then
\[
 r_{j+1}-r_j=\frac{Q_j(r_j)}{D_jr_j},\qquad
 r_j=\frac{B_j}{A_j-D_jr_{j+1}}.
\]
On $[0,1/2]$ the polynomial $Q_j$ is increasing and $4Q_j(1/2)=(4-m)j+8-5m<0$. If $r_j\le1/2$, the ratios decrease strictly thereafter. Their limit is positive since $r_j>B_j/A_j\to1/3$. The recurrence forces that limit to be $1/2$ or $1$, a contradiction. At the other end,
\[
 Q_j(1)=2(j+1),\qquad 25Q_j(3/5)=2j^2+(32-4m)j+50-24m.
\]
Both are positive in the indicated ranges. Concavity then shows that $r_j\ge3/5$ forces strict increase to $1$. But $e_j=1-r_j$ would satisfy, for large $j$,
\[
 e_{j+1}=\frac{B_j}{D_jr_j}e_j-\frac{2}{2j+m}
 \le\frac34e_j-\frac{2}{2j+m}.
\]
This first bounds $e_j$ by a geometric sequence and then forces $e_{j+1}<0$. Finally for $m=6$, starting with $r_8>1/2$ we get
\[
 r_7>\frac{114}{290-160/2}>.54,\qquad
 r_6>\frac{94}{234-126\cdot.54}>.56,
\]
\[
 .58<\frac{76}{184-96\cdot.56}<r_5<
 \frac{76}{184-96\cdot.6}<.61 .
\]
\end{proof}

From \eqref{eq:rec}, for $m=4$,
\[
 a_2=28v/3-4,\quad a_3=17v-22/3,\quad
 v=\frac{22/3-4r_3}{17-28r_3/3}.
\]
For $m=6$,
\begin{align*}
 a_2&=(19v-5)/2,& a_3&=(529v-179)/30,\\
 a_4&=(1702v-557)/60,& a_5&=(8740v-2861)/210,
\end{align*}
\[
 v=\frac{5722-3899r_5}{17480-11914r_5}.
\]
Both fractions are increasing in the indicated ratio. Lemma~\ref{lem:tail} yields the following bounds.
\begin{equation}\label{eq:v}
 \begin{array}{c|cc}
 m&v&G(0)\\ \hline
 4& .43243<v<.43275 & .21<G(0)<.27\\
 6& .327400<v<.327405 & .0616<G(0)<.065
 \end{array}
\end{equation}
To obtain the bounds at zero, put $k=m-2$. The formulas for $a_k$
and the bounds for $v$ give $a_k>0$. Since every subsequent ratio
lies between $1/2$ and $.61$, summing the two geometric series gives
\[
 \sum_{j=0}^{k-1}a_j+2a_k\le G(0)
 \le \sum_{j=0}^{k-1}a_j+\frac{a_k}{.39}.
\]
For instance, when $m=6$ the lower bound is increasing in $v$ and
at $v=.327400$ equals $4621/75000>.0616$. The same ratio bounds
give absolute convergence of the differentiated series at $s=1$.
For $m=4$ positivity of the tail gives $G''>0$. For $m=6$ we have
$a_3<0$ and $G''\ge2a_2+6a_3>0$. Since $G'(0)=0$ and
$G'(1)=2-4v$, it follows that $0\le G'\le2-4v$ and
$g_0(t)=t^{3-m}G(t)\ge G(0)$ for $0<t\le1$.

\subsection{The angular derivative}
Write $w'(1-s)=\sum b_js^j$. By \eqref{eq:wp},
\begin{equation}\label{eq:bj}
 b_j=(m-1)(a_j-a_{j-1})+(j+1)a_{j+1}
       -(-1)^j\binom{m-2}j .
\end{equation}
Substituting the preceding affine expressions in $v$ and using \eqref{eq:v} gives
\[
 \begin{aligned}
 m=4:\quad&0<b_0<.03,\quad b_1,b_2<0,\\
 m=6:\quad&-.0534<b_0<-.05335,\quad 0<b_1<.1318,\\
 &b_2<-.0766,\quad b_3,b_4<0.
 \end{aligned}
\]
For example $b_0=(m+3)v-3$ and for $m=6$ we have $b_4=5(a_4-a_3)+5a_5-1$. For $j\ge m-1$,
\[
 b_j/a_{j-1}=r_j(m-1+(j+1)r_{j+1})-(m-1).
\]
For $j\ge2m-3$ the right side is strictly greater than $(j-2m+3)/4\ge0$. For $m=4$, $r_5>60/(156-84/2)>.526$ and $r_4>46/(116-60\cdot.526)>.544$, giving $b_4>0$. For $m=6$, $r_8>136/(352-198/2)>.53$ gives $r_7>.55$, then $r_6>.57$. The lower bounds for $j=6,7,8$ are respectively
\[
 .57(5+7\cdot.55)-5,\quad .55(5+8\cdot.53)-5,\quad .53(5+9/2)-5,
\]
all positive. Thus $b_j>0$ for $j\ge m$.

The coefficients of $w'''(1-s)=\sum_{j\ge2}j(j-1)b_js^{j-2}$ change sign just once, from negative to positive. No sign is needed for $b_{m-1}$. Divide by the power of $s$ corresponding to the first positive term. The negative terms then have negative exponents and the positive terms have nonnegative exponents. The resulting function is increasing for $0<s\le1$. Thus as $t$ increases, $w'''(t)$ can only change from positive to negative.

\subsection{Short chords in dimension five}
Let $m=4$. By the preceding sign rule $w''$ has its minimum at an endpoint. From $5G''(0)=4mG(0)$ and \eqref{eq:wp},
\[
 w'(0)=0,\qquad w''(0)=-G(0)/5>-.054,\qquad w''(1)=-b_1>0.
\]
Thus $w''$ changes sign from negative to positive only once, so $w'$ has its maximum at an endpoint. It follows that
\[
 -.054t\le w'(t)\le.03,\qquad W(z,t)\ge-.027,\qquad
 w(t)\ge G(0)/2-.027t^2>0 .
\]
Using $G>.21$, $G'<.271$ and $z^{-2}\ge z^{-1}$ in \eqref{eq:angular} gives
\[
 \frac{L(t,z)}{z^2}
 \ge\frac{.21t}{z^2}+\frac{.21-.271t}{2z}-.054t-.027z
 \ge .078+(.21-.1355-.054)t\ge.078 .
\]
Since $(a-b)(w(a)-w(b))\le.03(a-b)^2$, \eqref{eq:endpoint} and \eqref{eq:exchange} hold with $\Psi_t(z)=.06(t-z)^2$ and $\delta=.018$.

\subsection{Short chords in dimension seven}
Let $m=6$. In the expansion of $G$ at zero, the recurrence with
$j=1$ gives $p_3=0$, as $p_1=0$ and $m-3=3$. Hence
$w'''(0)=10G'(0)-G'''(0)=0$ by \eqref{eq:wp}.
The increasing function obtained by dividing the series for
$w'''(1-s)$ by the power of $s$ attached to its first positive coefficient therefore vanishes
at $s=1$. It is nonpositive for $0<s\le1$, so $w'''\le0$ on
$[0,1]$. In particular $w''$ is nonincreasing, and the integral
defining $W$ shows that $W$ is nonincreasing in each variable.
Since $w'(0)=0$,
\[
 W(1,t)\le W(1,0)=1-3v-G(0)/2\le-.013 .
\]
Since $\sum_{j\ge0}b_j=w'(0)=0$, we may write
$w'(t)=\sum_{j\ge0}b_j(s^j-s^5)$. The $j=5$ term vanishes
regardless of the sign of $b_5$. The terms with $j=3,4$ are
nonpositive since $b_j<0$ and $s^j\ge s^5$. For $j\ge6$ both
inequalities reverse. Hence
\begin{align*}
 w'(t)&\le -.05335(1-s^5)+.1318(s-s^5)-.0766(s^2-s^5)\\
 &\le -.05335+.1318s-.0766s^2<.0034 .
\end{align*}
Complete the square for the last step. Put $(c_0,c_1,c_2)=(-.05335,.1318,-.0766)$. Integrating the first line gives
\[
 w(3/5)-w(0)\le
 \sum_{i=0}^2 c_i\left(\frac{1-(2/5)^{i+1}}{i+1}
             -\frac{1-(2/5)^6}6\right)<-.0008 .
\]
By concavity of $w'$ and $w'(0)=0$, the ratio $w'(t)/t$ is
nonincreasing. Thus $w$ attains its minimum on each interval $[0,b]$
at an endpoint. In particular $w>0$, since $w(0)=G(0)/2$ and
$w(1)=1-3v$. The preceding integral bound gives $w(3/5)<w(0)$, hence
$w'<0$ somewhere before $3/5$. It follows that $w$ is decreasing on
$[3/5,1]$ and that $w(a)\ge w(3/5)$ for $0\le a\le3/5$.
Consequently $w(b)\le w(a)$ whenever $a\le b$ and $b\ge3/5$.

Subtracting in \eqref{eq:angular} gives
\begin{align*}
 L(t,z)-zL(t,1)
 &=(1-z)tG-z(1-z)w'(t)+z^3W(z,t)-zW(1,t)\\
 &\ge (1-z)tG-z(1-z)\{w'(t)+(1+z)W(1,t)\}\\
 &\ge .0096z(1-z).
\end{align*}
We claim that $L(t,1)\ge.0007$. At $z=1$ the multiplier of $g'_0$ vanishes and
\[
 L(t,1)=\frac{1-3v-t^6+3t^2(2t-1)G(t)}{(1-t)^2}.
\]
Let $P_3=\sum_{j=0}^3a_j(1-t)^j$. By Lemma~\ref{lem:tail},
\[
 0\le G(t)-P_3
 \le a_4(1-t)^4\sum_{i\ge0}(.61)^i
 =\frac{a_4}{.39}(1-t)^4 .
\]
Here $a_4/.39<(1702\cdot.327405-557)/(60\cdot.39)<1/90$
by \eqref{eq:v}. In the numerator of $L(t,1)$ the coefficient of
$G$ is negative for $t<1/2$ and nonnegative for $t\ge1/2$.
Thus a lower bound needs the tail estimate only in the first range.
Replacing $G$ by $P_3$ in the quotient and cancelling $(1-t)^2$ gives
\[
 J=(1-3v)(1+2t)+\frac{172-527v}{5}t^2+
       \frac{2157v-707}{10}t^3+\frac{174-529v}{5}t^4 .
\]
The coefficients of $J$ about each fixed center are affine in $v$, so the following bounds follow by substituting the endpoints of \eqref{eq:v}. For $x=1/2-t\in[0,1/2]$,
\[
 J>.0086+x(.051-.243x^2+.16x^3)\ge.0086.
\]
The parenthesis is decreasing and positive at $1/2$. Since $t^2(1-2t)\le1/27$,
\[
 L(t,1)\ge J-t^2(1-2t)(1-t)^2/30>.0086-1/810>.0007 .
\]
On $[1/2,1]$ we have $L(t,1)\ge J$ by continuity at one. About $3/4$ the constant coefficient exceeds $.001$, the linear coefficient lies in $(0,.011)$, the quadratic coefficient exceeds $.256$, the cubic coefficient lies in $(0,.404)$, and the quartic coefficient is positive. Consequently $J>.001$ if $t\ge3/4$, while for $x=3/4-t\in[0,1/4]$,
\[
 J>.001-.011x+(.256-.404/4)x^2
 \ge .001-\frac{.011^2}{4\cdot.155}>.0008048>.0007 .
\]
Dividing the estimate for $L(t,z)-zL(t,1)$ by $z^2$ gives
\[
 \frac{L(t,z)}{z^2}\ge
 \frac{.0007+.0096(1-z)}{z}
 \ge\begin{cases}
 .0075,&0<z\le3/5,\\
 .0007,&3/5<z\le1 .
 \end{cases}
\]
This proves \eqref{eq:endpoint} with $\delta=.0007$ and
$\Psi_t(z)=.0068(t-z)^2$ for $z\le3/5$, and $\Psi_t(z)=0$
otherwise. To check \eqref{eq:exchange}, assume $a\le b$ by
symmetry. If $b\le3/5$, the mean value theorem gives
\[
 (a-b)(w(a)-w(b))\le.0034(a-b)^2
 \le .0068\big((t-a)^2+(t-b)^2\big).
\]
If $b>3/5$, then $w(b)\le w(a)$ by the monotonicity argument
above, so the left side of this last display is nonpositive.

\subsection{Extension to long chords}
Take $\ell=3$ for $m=4$ and $\ell=5/2$ for $m=6$. For $t\ge1$ put
\[
 B=\frac{(m+1)v-2}{\ell},\qquad A_0=v-B,\qquad
 g_0(t)=A_0+Bt^{-\ell}.
\]
The values and derivatives at one agree, being $v$ and $2-(m+1)v$. By \eqref{eq:v}, $B>0$ and $A_0>.37$ for $m=4$, $A_0>.210$ for $m=6$. Together with $g_0\ge G(0)$ on the short interval, these give the asserted $c_n$. Condition \eqref{eq:growth} follows from analyticity of $G$ at zero.

Put $\rho=1/t$ and $x=1/z$. For $t>1$, differentiation gives
\begin{align*}
 -E_t/t^{m-1}&=U(x^2+m-1)-m-Vx+Y(x-1/x)=:N(\rho,x),\\
 U&=mA_0+(m-\ell)B\rho^\ell,\\
 V&=\tfrac m2\rho\big((m-1)A_0+(m-1-\ell)B\rho^\ell\big),\\
 Y&=\tfrac \ell2(m-1-\ell)B\rho^{\ell+1}.
\end{align*}
Since $Y\le\ell(m-1-\ell)B/2<mA_0\le U$, we have $N_{xx}=2U-2Y/x^3>0$. Also
\begin{align*}
 N_x(\rho,1)
 &=2mA_0-\tfrac m2(m-1)A_0\rho+2(m-\ell)B\rho^\ell\\
 &\quad+(\ell-m/2)(m-1-\ell)B\rho^{\ell+1}.
\end{align*}
The last coefficient is nonpositive. By \eqref{eq:v}, $2\ell(m-\ell)B<m(m-1)A_0/2$, so $N_x(\rho,1)$ decreases in $\rho$ and is at least $N_x(1,1)>.038$. Thus $N(\rho,x)\ge N(\rho,1)=mU-m-V=:P(\rho)$. At $z=1$ the coefficient of $g_0'$ in \eqref{eq:D} vanishes.
Thus $E_t(1,1)$ depends only on $g_0(1)$ and $g_0'(1)$, which
agree on the two branches. Stationarity on the short branch gives
$P(1)=0$ by continuity from the right in $t$. We have
\begin{align*}
 P''(\rho)&=m\ell B\rho^{\ell-2}
  \left[(m-\ell)(\ell-1)-\tfrac12(m-1-\ell)(\ell+1)\rho\right]\ge0,\\
 -P'(1)&=\tfrac m2\big((m-1)A_0+(m-1-\ell)(\ell+1)B\big)-m\ell(m-\ell)B>.08 .
\end{align*}
The bounds at one are affine in $v$. For $m=6$, substitution of
the endpoints in \eqref{eq:v} gives $N_x(1,1)\ge.0391$ and
$-P'(1)\ge.0957975$. Convexity gives $P(\rho)\ge.08(1-\rho)$, so
\[
 -E_t\ge.08t^{m-2}(t-1),\qquad E(1,z)-E(t,z)\ge.04(t-1)^2 .
\]
Set $\Psi_t=\Psi_1$ for $t>1$, so \eqref{eq:exchange} still holds.
Adding the last estimate to \eqref{eq:endpoint} at $t=1$ gives
the lower bound $\Psi_1(z)+.04(t-1)^2+\delta(1-z)^2$ for
$zw(z)-E(t,z)$. Now use
\[
 .04(t-1)^2+\delta(1-z)^2
 =\frac{.04\delta}{.04+\delta}(t-z)^2+
   \frac{(.04(t-1)-\delta(1-z))^2}{.04+\delta}.
\]
Thus for all $t>0$ we have
\begin{equation}\label{eq:swap}
 E(t,a)+E(t,b)\le bw(a)+aw(b)-d_n\big((t-a)^2+(t-b)^2\big)
\end{equation}
with $d_5=9/725$ and $d_7=7/10175$, by taking $\delta=.018$ and $.0007$, respectively. Equality holds on the ball by \eqref{eq:weight}.

\section{Dimension eight}\label{sec:eight}
For $m=7$ the regular solution of \eqref{eq:ode} and the weight
in \eqref{eq:weight} are
\[
 G(t)=\frac{26t^4+14t^2+5}{156},\qquad
 w_{\mathrm{old}}(z)=\frac{5+2z^2-10z^4}{312}.
\]
In particular $w_{\mathrm{old}}(1)=-1/104$. Moreover the corresponding
$E$ has $E_{tt}(1,1)=7/12$ from the left. Even the comparison for
two equal angles fails. To change the stationarity equation while
preserving equality on the ball, we use functions on the boundary
which become first eigenfunctions on the round sphere.

\subsection{The spectral term}\label{sec:spectrum}
We first verify that the boundary is connected, so that we may
subtract a single mean in the Poincar\'e inequality.
Suppose that $\Sg$ is disconnected. Let $u$ be the harmonic extension of boundary
data that are constant on each component and take two distinct values.
Reilly's identity \cite{Reilly} reduces to
\[
 \int_M \bigl(|\hess u|^2+\Ric_M(\nabla u,\nabla u)\bigr)\,\dd V
 +\int_\Sg H(\partial_\nu u)^2\,\area=0 .
\]
Since $H\ge m$, the normal derivative vanishes. Green's formula then
gives $\int_M|\nabla u|^2\,\dd V=0$, a contradiction. Thus $\Sg$ is connected.

Since $\Ric_M\ge0$ and $C\ge\gamma$, the boundary eigenvalue estimate
of Changyu Xia \cite{Xia} gives $\lambda_1(-\Delta_\Sg)\ge m$
(see also \cite[Proposition~6]{XW}). The Rayleigh quotient applied to
$f-\bar f$ therefore gives, for every Lipschitz function $f$ on $\Sg$,
\begin{equation}\label{eq:poincare-general}
 m\int_\Sg (f-\bar f)^2\,\area\le
 \int_\Sg|\nabla^\Sg f|^2\,\area,\qquad
 \bar f=A^{-1}\int_\Sg f\,\area .
\end{equation}

For a pole $p$ take
\[
 f_p(x)=1-r^2/2=1-2t^2,\qquad
 \mu_p=\frac1A\int_\Sg f_p\,\area .
\]
The intrinsic distance on $\Sg$ dominates $d_M$, so $r$ is
$1$-Lipschitz on $\Sg$. Since $r$ is bounded, $f_p$ is Lipschitz.
At every regular endpoint, $\nabla^\Sg f_p=-rV$ and
$|\nabla^\Sg f_p|^2=4t^2(1-b^2)$. Lemma~\ref{lem:regular}
and \eqref{eq:poincare-general} with $m=7$ give
\begin{equation}\label{eq:poin}
 \int_\Sg X_{\mu_p}(t,b)\,\dd A_x\ge0,\qquad
 X_\mu(t,z)=4t^2(1-z^2)-7(1-2t^2-\mu)^2.
\end{equation}
On the unit ball $f_p(x)=\langle p,x\rangle$, so $\mu_p=0$ and
the integral in \eqref{eq:poin} vanishes.

\subsection{Controlling the two means}
For a fixed pole, the integral in \eqref{eq:poin} can be added to
the divergence estimate with a positive coefficient. The parameter
$\mu_p$ is then constant in $x$. After reversing the chord, however,
the parameter becomes $\mu_x$. We prove a bound uniform in the mean
at each endpoint, so that the two means can be chosen independently.

To simplify the coefficients, we multiply the weights and the
endpoint expression by $N=625/2$. Set $a_*=31/2$ and define
\begin{align}
 \psi(t)&=
 \begin{cases}
 52+28t^{-2}+10t^{-4}+28t^2-62t^4,&0<t\le1,\\
 56-288(t-1)+950(t-1)^2,&t\ge1,
 \end{cases}\notag\\
 \psi_\mu(t)&=\psi(t)-4a_*\mu t^2+2a_*\mu^2t^4,\notag\\
 \mathcal F_\mu(t,z)&=t^7\{N+D[\psi_\mu](t,z)+a_*X_\mu(t,z)\},\label{eq:Fmu}\\
 w(z)&=5+2z^2-10z^4-10z^6+21z^8 .\notag
\end{align}
The two pieces of $\psi$ agree to first order at $1$, with value $56$ and derivative $-288$. On $(0,1]$, $\psi\ge56$ since $28t^2-62t^4\ge-34$. Completing squares gives the global bound
\[
 \psi_\mu=\psi-31+31(\mu t^2-1)^2
 \ge56-\frac{288^2}{3800}-31=\frac{N}{100}+\frac{181}{3800}.
\]
Also $w(0)=5$ and, for $q=z^{-2}-1\ge0$,
\[
 (1+q)^4w(z)=8-4q+26q^2+22q^3+5q^4>0.
\]
Direct substitution gives $\mathcal F_0(z,z)=zw(z)$ and $(\partial_t\mathcal F_0)(z,z)=0$ for $0<z\le1$. To prove \eqref{eq:endpoint} with $\delta=.01$ for every real $\mu$, first write $T=t^2$, $\xi=7/2-t/z+tz$ and $Y=7-2D[t^4](t,z)$. Expansion gives
\begin{align*}
 \frac{\mathcal F_\mu-\mathcal F_0}{a_*t^7}
 &=4\mu(1-t/z)\xi-Y\mu^2,\\
 Y/t^2&=J+2\xi^2-(3+2tz)\xi,\qquad J=7/T+14T-14 .
\end{align*}
For all $t>0$, $J-(1.5+t)^2=7/t^2+13t^2-3t-16.25>0$. Indeed for $t\le.94$ use $2\sqrt{91}>19.07$, and for $t\ge.94$ the derivative $-14/t^3+26t-3$ is positive and increasing. Thus $Y/t^2-\xi^2=J-(1.5+tz)^2+(\xi-1.5-tz)^2>0$. In particular $Y>0$. Completing the square gives
\[
 4\mu(1-t/z)\xi-Y\mu^2
 =-Y\left(\mu-\frac{2(1-t/z)\xi}{Y}\right)^2
   +\frac{4(1-t/z)^2\xi^2}{Y}.
\]
This yields
\begin{equation}\label{eq:mean}
 \mathcal F_\mu\le\mathcal F_0+
 a_*t^5\frac{(t-z)^2}{z^2}R,\qquad
 R=\frac{4\xi^2}{J+2\xi^2-(3+2tz)\xi}\le4 .
\end{equation}
If $\xi\le0$, we have $R\le2$ since $J>0$. For $t\le z$ we claim
\begin{equation}\label{eq:K}
 R\le K=1/2+6t^2 .
\end{equation}
Indeed $5/2\le\xi\le7/2$. With $M=2-4/K$, it suffices to show $J+M\xi^2-(3+2t)\xi\ge0$. For $t\le1/2$ we have $M\le0$. For $1/2\le t\le5/8$, $7M\le3+2t$ by $M'=48t/K^2>2/7$ and comparison at $5/8$. Thus for $t\le5/8$ the minimum on the indicated interval is at $\xi=7/2$. Multiplication of that value by $KT/7$ gives
\[
 (1+2t^4-t^3)K-7t^2=1/2-t^2+(2t-1)t^3K>0 .
\]
For $t\le1/2$, $(1-2t)t^3K<1/4$. For $1/2\le t\le5/8$ the last term is nonnegative. On $[5/8,.77]$, $J$ decreases and $M$ increases. Splitting at $.66,.70,.75$, use the right endpoint for $J,3+2t$ and the left endpoint for $M$. The four comparisons giving $4JM>(3+2t)^2$ are
\[
 \begin{aligned}
 4(8.16)(.59)&>4.32^2,&4(7.14)(.71)&>4.40^2,\\
 4(6.31)(.83)&>4.50^2,&4(6.10)(.96)&>4.54^2.
 \end{aligned}
\]
This proves the quadratic inequality. For $t\ge.77$ use $R\le4<K$.

\subsection{The short chord inequality}
For $0<t\le1$, take $\Psi_t(z)=(w(z)-w(t)+6(z-t))^2/12$. Writing $T_z=w(z)-w(t)+6(z-t)$, we obtain \eqref{eq:exchange} from
\[
 \frac{T_a^2+T_b^2}{12}-(a-b)(w(a)-w(b))
 =\frac{(T_a+T_b)^2+(w(a)-w(b)-6(a-b))^2}{24}.
\]
Set $V=(w(z)-w(t))/(z-t)$, $Q=z(6+V)$, and $L=z^2(zw(z)-\mathcal F_0(t,z))/(t-z)^2$, extending by continuity. In \eqref{eq:angular} take $G=t^4\psi$ and add $4a_*t^9z^2$ to the right side, since the only additional nonaffine angular term in $\mathcal F_0$ is $-4a_*t^9z^2$. Equivalently, direct division gives
\begin{equation}\label{eq:Leight}
\begin{aligned}
 L={}&10t+5z+28t^3-14t^2z+4tz^2+2z^3\\
 &+52t^5-78t^4z-10\sum_{i=0}^3(i+1)t^iz^{5-i}\\
 &+28t^7-70t^6z-10\sum_{i=0}^5(i+1)t^iz^{7-i}\\
 &-62t^9+217t^8z+168t^7z^2
        +21\sum_{i=0}^6(i+1)t^iz^{9-i}+62t^9z^2 .
\end{aligned}
\end{equation}
To check the division, multiply $\sum_{i=0}^{k-1}(i+1)t^iz^{k-1-i}$ by $(z-t)^2$ to get $z^{k+1}-(k+1)t^kz+kt^{k+1}$. By \eqref{eq:mean}, the inequality
\begin{equation}\label{eq:short8}
 L-.01z^2-a_*t^5R\ge Q^2/12
\end{equation}
implies \eqref{eq:endpoint} with $\delta=.01$ upon multiplication by $(t-z)^2/z^2$.

Let $h=\max(t,z)$, $u=\min(t,z)/h$, $U=h^{-2}$, and $(t,z)=h(\tau,\zeta)$. By \eqref{eq:mean} and \eqref{eq:K}, $R\le R_*=\rho+\sigma t^2$, where
\[
 R_*=
 \begin{cases}
 1/2+6t^2,&(\tau,\zeta)=(u,1),\\
 2,&(\tau,\zeta)=(1,u),\quad u\le1/4,\\
 4,&(\tau,\zeta)=(1,u),\quad u\ge1/4 .
 \end{cases}
\]
In the second case $\xi=7/2-1/u+t^2u\le7/2-4+1/4<0$. Where cases overlap either bound may be used.

Let $L_j$ denote the homogeneous part of degree $j$ in \eqref{eq:Leight}, evaluated at $(\tau,\zeta)$. Put
\begin{align*}
 A_1&=L_1-.01,& B_1&=L_3,& C_1&=a_*\rho\tau^5-L_5,\\
 D_1&=a_*\sigma\tau^7-L_7,& E_1&=L_9,& F_1&=62\tau^9\zeta^2 .
\end{align*}
Write $s_i=1+u+\cdots+u^{i-1}$ and set
\[
 \alpha=2s_2,\qquad \beta=10s_4,\qquad \chi=10s_6,\qquad
 \delta_1=21s_8,\qquad \eta=\zeta^2 .
\]
For fixed $u$ and fixed choice of direction define
\begin{align}
 X(U)&=6U^2+\alpha U^{3/2}-\beta U^{1/2}-\chi U^{-1/2}+\delta_1 U^{-3/2},\notag\\
 P(U)&= A_1U^4+B_1U^3-C_1U^2-D_1U+E_1+F_1/U-\eta X(U)^2/12 .\label{eq:scale}
\end{align}
The identity $(z^i-t^i)/(z-t)=h^{i-1}s_i$ gives $X=U^2(6+V)$. Since $h\le1$,
\[
 \frac{Q^2}{h^9}=\eta hX^2\le\eta X^2,\qquad
 \frac{z^2}{100h^9}\le.01U^4,\qquad
 \frac{t^5 R_*}{h^9}=\rho\tau^5 U^2+\sigma\tau^7U .
\]
Hence the left side of \eqref{eq:short8} minus the right side is at least $h^9P(U)$. In particular the upper bound for the mean correction contributes only a quadratic and a linear term, both of which disappear after three derivatives.

\begin{lemma}\label{lem:third}
For either direction and every $0\le u\le1$, $P'''(U)>0$ on $[1,\infty)$.
\end{lemma}
\begin{proof}
The negative integer powers in $X^2$ are $(\chi^2-2\beta\delta_1)U^{-1}-2\chi\delta_1 U^{-2}+\delta_1^2 U^{-3}$. On differentiating \eqref{eq:scale} three times we get $P'''=I+II$, where
\begin{align*}
 I={}&24(A_1-3\eta)U+6B_1-\eta\alpha^2/2\\
 &-\frac{\eta}{8}\left(105\alpha\sqrt U-\frac{15\beta}{\sqrt U}
       +\frac{3\chi}{U^{3/2}}+\frac{3\delta_1}{U^{5/2}}\right),\\
 II={}&\frac{\eta}{U^6}\left[5\delta_1^2-(4\chi U+\beta U^2)\delta_1+\frac{\chi^2U^2}2\right]
 -\frac{6F_1}{U^4} .
\end{align*}
Use $\sqrt U\le U$, $\alpha\le4$ and $\chi+\delta_1\le31+197u$. When $(\tau,\zeta)=(u,1)$, $A_1=4.99+10u$ and $B_1=2+u(4-14u+28u^2)\ge2$. Thus
\[
 I\ge(21.51+213.75u)U+4-\tfrac38(31+197u)>13+139u .
\]
When $(\tau,\zeta)=(1,u)$, $A_1=9.99+5u$ and $B_1=28-14u+4u^2+2u^3\ge18$ by monotonicity. Since $\eta=u^2$,
\[
 I\ge (239.76+120u-124.5u^2)U+108-8-3\cdot228/8\ge235U+14 .
\]

For $1\le U\le9/5$, $\beta\le\chi$ and $\delta_1\ge2.1\chi$, whence $4\chi U+\beta U^2\le10.44\chi\le5\delta_1$. In the first direction, the arithmetic-geometric mean inequality gives $\chi\ge60u^{5/2}$. Hence $\chi^2/2\ge1800u^5\ge372u^9=6F_1$ and $II\ge0$. In the other direction $\chi\ge10(1+u)\ge20u$, so
\[
 -II\le(372u^2-200u^4)/U^4\le372^2/800<173<I .
\]

For $U\ge9/5$, complete the square in $\delta_1$ to obtain
\[
 -II\le\eta\frac{(4\chi+\beta U)^2/20-\chi^2/2}{U^4}+\frac{6F_1}{U^4}.
\]
The numerator of the first fraction is $.3\chi^2+.4\beta\chi U+.05\beta^2U^2$, so the fraction decreases in $U$. At $U=9/5$ it is a polynomial in $u$ with nonnegative coefficients, hence convex. Its endpoint values are less than $12$ and $293$, so it is bounded above by $12+281u$. In the first direction we obtain $-II\le12+281u+36u^9\le12+317u$.
Using the lower bound for $I$ at $U=9/5$ gives
\[
 I+II\ge31.093+310.875u-(12+317u)
       =19.093-6.125u\ge12.968>0 .
\]
In the second direction $-II\le293+36<235\cdot9/5+14\le I$.
\end{proof}

\subsection{A quadratic lower bound from convexity}
\begin{lemma}\label{lem:tangent}
Suppose $P\in C^3[1,\infty)$ and $P'''\ge0$. If for some $r>1$,
\[
 P(1)>0,\qquad \big(2P(r)-(r-1)P'(r)\big)^2<4P(1)P(r),
\]
then $P(U)>0$ for every $U\ge1$.
\end{lemma}
\begin{proof}
The function
\[
 G(U)=\frac{P(U)-P(1)}{U-1}=\int_0^1P'(1+y(U-1))\,\dd y
\]
is convex, including its continuous extension at one, because $P'$ is convex. Multiply the tangent inequality at $r$ by $U-1\ge0$ and add $P(1)$. For $x=(U-1)/(r-1)$ this gives
\[
 P(U)\ge P(1)(1-x)^2+\big(2P(r)-(r-1)P'(r)\big)x(1-x)+P(r)x^2 .
\]
This quadratic form in $(1-x,x)$ is positive definite by the two hypotheses, even when $x>1$.
\end{proof}

To apply the lemma, set $r=s^2$, $s>1$. With $u$ fixed, introduce the polynomial
\begin{equation}\label{eq:poly}
 \begin{aligned}
 Z(v)&=6v^7+\alpha v^6-\beta v^4-\chi v^2+\delta_1,\\
 \mathcal N(v)&=v^6P(v^2)\\
 &=A_1v^{14}+B_1v^{12}-C_1v^{10}-D_1v^8+E_1v^6+F_1v^4-\eta Z(v)^2/12 .
 \end{aligned}
\end{equation}
In the following expressions the prime denotes differentiation with respect to $v$ before $v=s(u)$ is substituted. Put
\begin{equation}\label{eq:abj}
 \mathcal A=\mathcal N(1),\quad \mathcal B=\mathcal N(s),\quad
 \mathcal J=2s^2\mathcal B-(s^2-1)\big(s\mathcal N'(s)/2-3\mathcal B\big).
\end{equation}
Since $s\mathcal N'(s)/2-3\mathcal B=s^8P'(s^2)$, we have $\mathcal J=s^8(2P(r)-(r-1)P'(r))$ and $\mathcal B=s^6P(r)$. Thus the required conditions are
\begin{equation}\label{eq:disc}
 \mathcal A>0,\quad\mathcal B>0,\qquad |\mathcal J|<2s^5\sqrt{\mathcal A\mathcal B}.
\end{equation}

\begin{lemma}\label{lem:disc}
For each choice of $R_*$ above and each $u$ in its range there is an $s>1$ satisfying \eqref{eq:disc}.
\end{lemma}
The proof is given in Appendix~\ref{app:disc}. Lemmas~\ref{lem:third}, \ref{lem:tangent} and~\ref{lem:disc} now give $P>0$, proving \eqref{eq:short8} and hence the short chord comparison.

\subsection{Long chords and the spectral correction}
Let $t\ge1$, $x=t-1$ and $y=z/t$. In this range we prove
\eqref{eq:endpoint} with $\delta=.01$ and
$\Psi_t(z)=(1-z)(8-w(z))$. At $t=1$ either choice of $\Psi_t$
is valid, provided the same choice is made at both ends of the chord.
If $y=1$, then $t=z=1$ and \eqref{eq:mean} gives
$\mathcal F_\mu(1,1)\le\mathcal F_0(1,1)=w(1)$.
Henceforth $0<y<1$.

Recalling $T=t^2$, we obtain from \eqref{eq:mean}
\[
 (1-y)^2 R=\frac{(7y-2+2Ty^2)^2(1-y)^2}
 {2-11y+(12T+7/T)y^2+4Ty^3},\qquad 1\le T\le y^{-2}.
\]
Replacing $7/T$ by its tangent $14-7T$ decreases the denominator to an affine function of $T$. Its minimum occurs at $T=1$ and equals
$Q=2-11y+19y^2+4y^3>0$, since $19y^2-11y+2$ has negative discriminant.
For affine functions $l,h$ with $h>0$,
\[
 (l^2/h)''=2(l'h-lh')^2/h^3\ge0.
\]
Thus only the two endpoints matter. With $L=(7y-2+2y^2)^2(1-y)^2$, we have
\[
 (1-y)^2R\le
 \max\left\{L/Q,\frac{49y^2(1-y)^2}{7-7y+14y^2}\right\}.
\]
The second fraction is at most $1/2$ by $y(1-y)\le1/4$ and the lower bound $49/8$ for its denominator. If $y\le1/5$, then $y(1-y)\le.16$ gives a bound of $.4$.
For the first fraction on $0\le y\le1/5$, use $R_0=2-7y-5y^2\ge.4$. We have
\[
 R_0Q-L=y^2(4+12y-112y^2-40y^3-4y^4)\ge0 ,
\]
since the expression in parentheses is concave and positive at both
endpoints. On $1/5\le y\le1$, the polynomial
\begin{equation}\label{eq:Dlong}
 D(y)=\tfrac35 Q(y)-L(y)
\end{equation}
is positive by the first two rows of Table~\ref{tab:long}.
Combining these bounds with $R\le4$ gives
\begin{equation}\label{eq:lngspec}
 (1-y)^2R\le
 \begin{cases}
  2-7y-5y^2,&0<y\le.2,\\
  .6,&.2\le y\le.615,\\
  4(1-y)^2,&.615\le y<1 .
 \end{cases}
\end{equation}
At a common endpoint both adjacent estimates hold.

\subsection{The angular remainder for long chords}
Since
\[
 w(z)-8=(z^2-1)(21z^6+11z^4+z^2+3)\le0
\]
setting $W_1(z)=w(z)-8(1-z)=zw(z)-\Psi_t(z)$ gives
\[
 bw(a)+aw(b)-W_1(a)-W_1(b)
 =(1-b)(8-w(a))+(1-a)(8-w(b))\ge0 .
\]
This proves \eqref{eq:exchange}. It remains to show $W_1(z)-\mathcal F_\mu(t,z)\ge.01(t-z)^2$.
The second order remainder of $W_1$ at one satisfies
\begin{align*}
 &W_1(z)-8+80(1-z)-(64+100z)(1-z)^2\\
 &\qquad=(1-z)^2(5-34z+65z^2+64z^3+53z^4+42z^5+21z^6)\ge0
\end{align*}
since $65z^2-34z+5>0$. Using $z\ge y$, $W_1\le8$ and $1-t^{-5}\le5x$, we get
\[
 t^{-5}W_1(z)\ge W_1(z)-40x
 \ge8-80(1-z)+(64+100y)(1-z)^2-40x .
\]
This holds even when $W_1$ is negative. Put
\[
 K=\frac{z^2}{t^7}\{W_1(z)-\mathcal F_0(t,z)-.01(t-z)^2\}.
\]
By \eqref{eq:mean} it suffices to prove $K\ge a_*(1-y)^2R$. Since $t^{-5}\le1$,
\begin{align*}
 K\ge{}&y^2\{8-80(1-z)+(64+100y)(1-z)^2-40x-.01(t-z)^2\}\\
 &-z^2\{N+D[\psi](t,z)+a_*X_0(t,z)\}.
\end{align*}

Substitute $z=(1+x)y$ and $\psi=56-288x+950x^2$. Using
\[
 -z^2D[\psi]=\psi(1-7y/2+6z^2)-\psi'(z-z^3)/2,\qquad
 -z^2X_0=7z^2(1-2t^2)^2-4z^2t^2(1-z^2)
\]
and collecting powers of $x$ gives
\begin{align*}
 K\ge{}&(1-y)^2 A_0-(1-y)B_0x+C_0x^2\\
 &+y^2(16368+2706y+1240y^2)x^3+y^2(11714+950y+930y^2)x^4\\
 &+62y^2(y^2+7)(6x^5+x^6),\\
 A_0={}&56+60y+125.99y^2+100y^3,\\
 B_0={}&288+86y+970.02y^2+499.98y^3+200y^4,\\
 C_0={}&950-4275y+5909.99y^2+2418.02y^3+993.99y^4+100y^5.
\end{align*}
Put $q=x/(1-y)$ and divide by $(1-y)^2$. Drop the terms of degrees five and six and decrease the coefficients of $q^3$ and $q^4$ to
\[
 D_0=(1-y)y^2(16320+2688y),\qquad E_0=11680(1-y)^2y^2.
\]
Taking tangents to $q^2$ and $q^3$ at $1/4$ and multiplying by $q\ge0$ gives
\[
 q^3\ge q^2/2-q/16,\qquad q^4\ge3q^2/16-q/32.
\]
Thus $K/(1-y)^2\ge A-Bq+Cq^2$ with the following local notation.
\begin{align*}
 A&=56+60y+125.9y^2+100y^3\le A_0,\\
 B&=288+86y+2355.1y^2-1082y^3+397y^4\ge B_0+D_0/16+E_0/32,\\
 C&=950-4275y+16259y^2-8778y^3+1839y^4
 \le C_0+D_0/2+3E_0/16.
\end{align*}
The signs of the three replacements follow from
\[
 \begin{aligned}
 A_0-A&=.09y^2,\\
 B-B_0-D_0/16-E_0/32&=y^2(y+4)/50,\\
 C_0+D_0/2+3E_0/16-C&=y^2(100y^3+.99y^2+.02y+.99).
 \end{aligned}
\]
All three differences are nonnegative. Since $q\ge0$, increasing
the coefficient $B$ decreases the linear term $-Bq$. Finally,
$C\ge950-4275y+7481y^2>0$, so completing the square yields
\[
 \frac{K}{(1-y)^2}\ge
 C\left(q-\frac{B}{2C}\right)^2+\frac{4AC-B^2}{4C}
 \ge\frac{4AC-B^2}{4C}.
\]

\subsection{Three inequalities in the angular ratio}
Write $M=4AC-B^2$ and $H=(1-y)^2M$. In view of \eqref{eq:lngspec} it suffices to prove, on the three respective intervals,
\[
 P_0=H-62CR_0\ge0,\qquad
 P_1=H-37.2C\ge0,\qquad
 P_2=M-248C\ge0 .
\]
Here $62=4a_*$. The last four rows of Table~\ref{tab:long} in
Appendix~\ref{app:disc} give positive lower bounds for these
polynomials. On the first two intervals these bounds give
$H\ge 62C(1-y)^2R$ by \eqref{eq:lngspec}. On the third interval use
$M\ge248C$ and $R\le4$. In all three cases
\[
 K\ge\frac{(1-y)^2M}{4C}\ge a_*(1-y)^2R ,
\]
as required.

\subsection{Conclusion of the comparison}
Combining \eqref{eq:endpoint} and \eqref{eq:exchange} for the two ranges proves, for arbitrary real endpoint means,
\begin{equation}\label{eq:final8}
 \mathcal F_{\mu_x}(t,a)+\mathcal F_{\mu_p}(t,b)
 \le b w(a)+a w(b)-\frac{(t-a)^2+(t-b)^2}{100}.
\end{equation}
To apply Proposition~\ref{prop:pair}, use the angular weight $w/N$ and set
\[
 g_p(t)=\frac{\psi_{\mu_p}(t)}{N},\qquad
 U_p(x)=\frac{a_*}{N}X_{\mu_p}(t,b).
\]
The function $p\mapsto\mu_p$ is continuous and bounded by compactness,
so \eqref{eq:growth} holds uniformly. The mean $\mu_p$ is fixed
when $D$ differentiates $g_p$ in $t$. On reversing the chord we must
use the mean at the other endpoint. By linearity of $D$,
\[
 E_p(x)=\frac{\mathcal F_{\mu_p}(t,b)}{N},\qquad
 E_x(p)=\frac{\mathcal F_{\mu_x}(t,a)}{N}.
\]
Thus \eqref{eq:final8} gives \eqref{eq:pair} without requiring
$\mu_p=\mu_x$. The integral condition on $U_p$ follows from
\eqref{eq:poin}. Since $g_p\ge1/100$, we may take
$c_8=1/100$ and $d_8=1/(100N)=1/31250$.
On the unit ball both means vanish, $a=b=t$, and the integral of
$U_p$ is zero. Equality in \eqref{eq:pair} then follows from
$\mathcal F_0(t,t)=tw(t)$.

\begin{proof}[Proposed proof of Theorem~\ref{thm:area} and Corollary~\ref{cor:deficit}]
Apply Proposition~\ref{prop:pair} with \eqref{eq:four}, \eqref{eq:six}, \eqref{eq:swap} and \eqref{eq:final8}, using the indicated normalization in each case. Its evaluation on the unit ball gives angular integral $\omega_m$ in every dimension. Thus \eqref{eq:gap} proves \eqref{eq:quant} and $A\le\omega_m$. The equality statement identifies the normalized manifold with the closed unit ball. Undoing the scaling gives \eqref{eq:area} with the asserted rigidity.
\end{proof}

\appendix
\section{Polynomial estimates in dimension eight}\label{app:disc}

For a polynomial $p(x)=\sum_{k=0}^d c_kx^k$ of degree at most $d$, put
\begin{equation}\label{eq:coeff}
 b_j(p;d)=\sum_{k=0}^j\frac{\binom jk}{\binom dk}c_k,
 \qquad 0\le j\le d .
\end{equation}
These are the coefficients of $p$ in the Bernstein basis of degree $d$.
Indeed, expanding $x^k(x+(1-x))^{d-k}$ and collecting terms gives
\[
 p(x)=\sum_{j=0}^d b_j(p;d)\binom dj x^j(1-x)^{d-j}.
\]
The basis functions are nonnegative on $[0,1]$ and sum to one.
Thus a common lower bound for the coefficients is a lower bound for
$p$ on the entire interval.

\subsection{Short chords}
\begin{proof}[Proof of Lemma~\ref{lem:disc}]
In the notation of \eqref{eq:abj}, set
\[
 \mathcal D=4s^{10}\mathcal A\mathcal B-\mathcal J^2.
\]
It suffices to prove $\mathcal A>0$ and $\mathcal D>0$, since these
two inequalities also imply $\mathcal B>0$.
In each row of Table~\ref{tab:short}, let $0\le x\le1$ and put
$u=\tau\zeta$. The first two rows cover $t\le z$, with
$(\rho,\sigma)=(1/2,6)$. The last two cover $z\le t$, with
$(\rho,\sigma)=(2,0)$ and $(4,0)$, respectively. In each case the indicated choice of $s$ is greater than one.

\begin{table}[!htbp]
\centering
\caption{Lower bounds for the Bernstein coefficients for short chords.}
\label{tab:short}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\tau$ & $\zeta$ & $s$ & $b_j(\mathcal A;16)$ & $b_j(\mathcal D;42)$\\
\midrule
$5x/8$ & $1$ & $5/4$ & $1$ & $1\,200$\\
$(5+3x)/8$ & $1$ & $5/4+3x/10$ & $19$ & $3\,800$\\
$1$ & $x/4$ & $3/2$ & $24$ & $36\,000\,000$\\
$1$ & $(1+3x)/4$ & $5/4+3x/10$ & $18$ & $150\,000$\\
\bottomrule
\end{tabular}
\end{table}

For the calculation, write $\mathcal N(v)=\sum_{i=0}^{14}f_i(x)v^i$
as in \eqref{eq:poly}. By \eqref{eq:abj},
\[
 \mathcal A=\sum_i f_i,\quad
 \mathcal B=\sum_i f_i s^i,\quad
 \mathcal J=\sum_i f_i s^i\big((5-i/2)s^2+i/2-3\big).
\]
In particular the derivative in \eqref{eq:abj} acts only on $v^i$.
The degrees of $(\mathcal A,\mathcal D)$ in the four rows are
$(14,28)$, $(14,39)$, $(16,32)$ and $(16,42)$.
For example, in the first row
$\mathcal A=31/25+(115/16)x+O(x^2)$, so its first two coefficients
in degree $16$ are $31/25$ and $10811/6400$.
Applying \eqref{eq:coeff} to the above sums and their products
gives the last two columns of Table~\ref{tab:short} for every $j$.
Both columns are positive, proving \eqref{eq:disc}.
\end{proof}

\subsection{Long chords}
For each polynomial $P$ in Table~\ref{tab:long} and the indicated
interval $[a,b]$, take $p(x)=P(a+(b-a)x)$. The entries in the last
column follow from \eqref{eq:coeff} with
\[
 c_k=(b-a)^k\sum_{i=k}^d\binom ik a^{i-k}[y^i]P(y).
\]
Here $D$ is given by \eqref{eq:Dlong} and $P_0,P_1,P_2$ are the
polynomials in the angular ratio at the end of Section~\ref{sec:eight}.
The bounds in both tables can be checked in rational arithmetic
by substituting the indicated polynomials into \eqref{eq:coeff} for
each $j=0,\ldots,d$.

\begin{table}[!htbp]
\centering
\caption{Lower bounds for the Bernstein coefficients for long chords.}
\label{tab:long}
\begin{tabular}{@{}cccc@{}}
\toprule
$P$ & $[a,b]$ & $d$ & Lower bound for $b_j(p;d)$\\
\midrule
$D$   & $[.2,.46]$   & $6$  & $.02$\\
$D$   & $[.46,1]$    & $6$  & $.009$\\
$P_0$ & $[0,.2]$     & $10$ & $2\,500$\\
$P_1$ & $[.2,.3]$    & $10$ & $150$\\
$P_1$ & $[.3,.615]$  & $10$ & $600$\\
$P_2$ & $[.615,1]$   & $8$  & $20\,000$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section*{AI use and scope of verification}

I used OpenAI Codex to generate most of the manuscript
and substantial parts of the proposed argument. These include the
weighted comparison inequalities, the auxiliary functions in
Sections~\ref{sec:odd} and~\ref{sec:eight}, and the polynomial estimates
in Appendix~\ref{app:disc}.

To the best of my knowledge, no part of this work has been both
checked and understood by a human. The geometric comparison and the
equality argument remain unverified by a human.

\paragraph{Exact arithmetic.}
I also used Codex to generate the Python scripts in
\texttt{anc/}. With SymPy, the scripts check selected algebraic
inequalities in dimensions seven and eight, including the Bernstein
coefficient bounds in Tables~\ref{tab:short} and~\ref{tab:long}.
The checks can be run with \texttt{python anc/verify\_all.py}
using Python~3.8.5, SymPy~1.6.2 and mpmath~1.1.0.

\paragraph{Lean formalization.}
I used Codex to develop five Lean~4 projects, one for each dimension
in Theorem~\ref{thm:area}. Each project starts from the geometric
hypotheses of that theorem. It constructs the intrinsic distance
from the metric and uses normalized Hausdorff measure for boundary
area. The formal proof gives the area bound and its equality case.
In the equality case it constructs a diffeomorphism to the closed
Euclidean ball of radius $1/k$ and proves that the pullback of the
Euclidean metric agrees with the given metric on the full tangent
space, including at boundary points.

The \href{https://github.com/beigufengxue666-commits/wang-boundary-area-lean/tree/1454cace14ba869019507bd40aee6a898eacbba5}{source files and verification logs}
are archived in the project repository at commit \texttt{1454cace14ba}.
For each $n$ from four through eight, the main statement is
\texttt{riemannian\_boundary\_area} in \texttt{RiemannianArea.lean}
in the corresponding dimension directory under \texttt{Formalization}.
The proofs use Lean~4.24.0 and Mathlib~v4.24.0. Kernel replay in all
five projects reports only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} as axioms. The formal proofs follow their
own route to Theorem~\ref{thm:area}. Their scope excludes the
quantitative deficit estimates and the volume consequence.
These computational checks do not constitute human review.

\end{document}